\documentclass[a4paper,UKenglish]{lipics-v2021}
\pdfoutput=1
\hideLIPIcs
\nolinenumbers
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{xurl}
\hypersetup{hidelinks}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\OO}{\mathcal{O}}
\DeclareMathOperator{\disc}{disc}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\ord}{ord}

\newcommand{\classP}{\mathsf{P}}
\newcommand{\classNP}{\mathsf{NP}}
\newtheorem{auxlemma}{Lemma}[section]
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanrev}{631f9aa9825d1d9af96ce68885694aa797821816}
\newcommand{\leanfile}[2]{\href{https://github.com/toghrul-karimov/skolem-complexity/blob/\leanrev/#1}{\lean{#2}}}
\newcommand{\leandecl}[3]{\leanfile{Skolem/#1.lean\#L#2}{#3}}
\newcommand{\coRP}{\mathsf{coRP}}

\title{On the Complexity of the Skolem Problem}
\titlerunning{On the Complexity of the Skolem Problem}

\author{Piotr Bacik}{Department of Computer Science, Oxford University, UK \and
  Max Planck Institute for Software Systems, Saarland Informatics Campus, Germany}{}{}{}
\author{Toghrul Karimov}{Max Planck Institute for Software Systems, Saarland Informatics Campus, Germany}{}{}{}
\author{Rupak Majumdar}{Max Planck Institute for Software Systems, Saarland Informatics Campus, Germany}{}{}{}
\author{Jo\"el Ouaknine}{Max Planck Institute for Software Systems, Saarland Informatics Campus, Germany}{}{}{}
\author{James Worrell}{Department of Computer Science, Oxford University, UK}{}{}{}
\authorrunning{P.~Bacik, T.~Karimov, R.~Majumdar, J.~Ouaknine, and J.~Worrell}
\Copyright{Piotr Bacik, Toghrul Karimov, Rupak Majumdar, Jo\"el Ouaknine, and James Worrell}

\begin{document}
\maketitle
\begin{abstract}
The Skolem Problem asks to determine whether an integer linear recurrence sequence (LRS) has a zero. Decidability had remained open since the early 1930s, and was finally established as part of a series of mathematical breakthroughs in December 2026 by an Anthropic team consisting of L.~Alp\"oge, an anonymous collaborator, and Claude.
Building on some of these advances (notably the solution to a weak, many-term version 
of the famous $abc$ conjecture), we prove that at every fixed order there is a deterministic polynomial-time algorithm that takes an LRS as input and computes its entire zero set. The algorithm is fixed-parameter tractable in the number of distinct nonzero characteristic
roots of the given recurrence, with arbitrary multiplicities. We achieve this by showing that at fixed order we need only inspect $O(s)$ initial terms, where $s$ is the bitsize of the data defining the LRS, and can recover later zeros by solving polynomial equations.
At unrestricted order we can compute the entire zero
set in randomised single-exponential time.
We have formalised the mathematical core of these algorithms in Lean.
\end{abstract}

\section{Introduction}\label{sec:intro}

The \emph{Skolem Problem} asks to determine whether an integer linear recurrence
sequence (LRS) has a zero. The input specifies an order $N\ge1$,\footnote{The order of an LRS is usually defined as the smallest $N$ for which it satisfies an equation of the form~\eqref{eq:lrs}. Here $N$ is the order of the supplied recurrence, which need not be minimal.} the
first $N$ terms $u_0,\ldots,u_{N-1}$, and $N$ coefficients giving the rule
\begin{equation}\label{eq:lrs}
  u_{n+N}=c_0u_n+c_1u_{n+1}+\cdots+c_{N-1}u_{n+N-1}
       \qquad(n=0,1,\ldots).
\end{equation}
All coefficients and initial terms are integers. We assume that $c_0 \neq 0$.

LRS are ubiquitous in computer science and mathematics, and, unsurprisingly, the Skolem Problem arises in connection with many topics in theoretical computer science and other areas, including loop termination, automata theory, formal power series, stochastic systems, matrix semigroups, and control theory. For a thorough overview of the Skolem Problem and connections to related topics and literature, we refer the reader to the recent survey~\cite{survey}.

At order $2$, decidability of the Skolem Problem is elementary (and folklore). At orders $3$ and $4$, however, decidability was only achieved in the mid-1980s by Mignotte, Shorey, and Tijdeman~\cite{MST84}, and independently by Vereshchagin~\cite{Ver85}. These results were obtained by using Baker's celebrated theorem on linear forms in logarithms and its $p$-adic analogue to exhibit an upper bound on the index of the first zero of a given LRS (if one exists at all).
The bound in question has magnitude exponential in the bitsize of the data defining the LRS, whence it follows that an algorithm with complexity in $\classNP^{\mathsf{RP}}$ can readily be derived~\cite[App.~C]{COW16}. In fact,
at any order, the \emph{Bounded Skolem Problem} (given an LRS and a bound $T$ given in binary, does the LRS harbour a zero among its first $T$ terms?)\ 
can be decided in $\classNP^{\mathsf{RP}}$ via the same algorithm.
Nevertheless, at orders $5$ and above, the decidability of the Skolem Problem remained open until very recently.

The first significant advance in complexity arose in early 2026, lowering the complexity of solving the Skolem Problem at orders $3$ and $4$ to $\coRP$~\cite{BOW26}, ostensibly a full exponential improvement. The authors in fact place 
the Bounded Skolem Problem in $\coRP$ at every fixed order. Note that the dependence on the order is essential, since it is known that the Bounded Skolem Problem is $\classNP$-hard in full generality~\cite[proof of Thm.~6]{ABV17}.

On 7 December 2026, Alp\"oge, Anonymous, and Claude at Anthropic
announced a proof of decidability at all orders~\cite{AAC03,Sutherland}. Their proof yields an upper bound $B$ on the index of the first zero of the LRS (if one exists at all). Although $B$ has astronomical dependence on the order of the LRS (a sevenfold tower of exponentials!), it is merely of singly exponential magnitude in the bitsize of the description of the LRS at every fixed order. Together with~\cite{BOW26}, this immediately places the Skolem Problem in $\coRP$ at every fixed order, and in $7$-EXPTIME overall.

\textbf{The main contribution of this paper is to prove that \emph{at every fixed order, the Skolem Problem is decidable in deterministic polynomial time}. In fact, we show how to compute in polynomial time the entire zero set
$Z(\boldsymbol{u})=\{n\in\N:u_n=0\}$.} By the classical
Skolem--Mahler--Lech theorem~\cite{Skolem}, this set consists of a
finite union of points and infinite arithmetic progressions. Our algorithm
returns such a union with all pieces disjoint. It can therefore also output
the first zero, if any, and count the zeros in any prescribed finite interval.

At unrestricted order we can compute the entire zero set in deterministic doubly exponential time. If we allow randomisation, we can do so in
\emph{single-exponential time}. Our algorithm never misses a zero,
and the probability that it reports even one spurious zero is at most
$e^{-1}$ (Thm.~\ref{thm:unrestricted}).

We outline and illustrate in the remainder of this introduction some of the key mathematical ideas and tools that we have used to achieve these results. Let us however point out from the outset
that we do \emph{not} make use of Alp\"oge \emph{et al.}'s bound $B$ in any of our proofs (other than for comparison), but rely instead on some of the other December 2026 results, such as a weak many-term $abc$ inequality (a solution to a version of the famous $abc$ conjecture).  
We have formalised in Lean the mathematical core of all our algorithms, including the requisite number-theoretic theorems and facts (see Sec.~\ref{sec:lean}).
The proofs are available on \href{https://github.com/toghrul-karimov/skolem-complexity}{GitHub}~\cite{SkolemLean}.
Our resulting complexity-theoretic claims are accompanied by English-language mathematical proofs, but have not been formalised in Lean.

\subsection{How far can the first zero lie?}

Fix an integer $J\ge 2$, and consider the following two LRS,\footnote{The two LRS are given in closed exponential-polynomial form. We provide the recurrence and initial terms momentarily.}
each of which has a single zero occurring at index~$J$.
\[
   \text{A}\qquad a_n=2^n-2^J
   \qquad\qquad
   \text{B}\qquad b_n=(n-J)2^n+(n-J)3^n .
\]

Let $s(\boldsymbol{u})$ denote the bitsize of the data defining the LRS $\boldsymbol{u}$, i.e., the coefficients and initial terms, both given in binary. When the context is clear, we may simply write $s$ rather than $s(\boldsymbol{u})$.
Note that under any encoding, the order $N$ can always be recovered, and $N < s$.

\paragraph*{A. Two nonzero terms cancel.}
The recurrence is $a_{n+2}=3a_{n+1}-2a_n$. The first two terms are
$1-2^J$ and $2-2^J$. Already $|a_0|$ requires $J$ bits, so $s=\Theta(J)$.
A scan of the first $O(s)$ terms will find the zero.

\paragraph*{B. Both terms vanish separately and simultaneously.}
The recurrence $b_{n+4}=10b_{n+3}-37b_{n+2}+60b_{n+1}-36b_n$ is independent
of $J$. Its four initial terms are
\[
             -2J,\quad 5(1-J),\quad 13(2-J),\quad 35(3-J).
\]
Thus here $s=\Theta(\log J)$. Scanning through the first $J$ terms takes exponential time.

For $J=1\,000\,000$, for example, the first magnitude in A takes a million bits, whereas the first in B takes just 21 bits. Yet in B the common factor $n-J$ gives the answer at once, since $2^n+3^n$ is always positive.

At fixed order we bound the index of any cancellation between suitable
groups of terms by a linear function of $s(\boldsymbol{u})$. We find every other zero
by solving polynomial equations. These include isolated zeros like
the one in B, which can occur exponentially late.

\subsection{Computing the zero set}

Define the \emph{characteristic roots} of recurrence~\eqref{eq:lrs} to be the roots of the associated polynomial $f(X)=X^N-\sum_{i<N}c_iX^i$. Denote by $m$ the
number of distinct characteristic roots. As we recall in Sec.~\ref{sec:two}, every LRS $\boldsymbol{u} = \langle u_n \rangle_{n=0}^{\infty}$
admits an exponential-polynomial closed form, \emph{viz.},
\begin{equation}\label{eq:exp_poly}
              u_n=\sum_{i=1}^m p_i(n)\alpha_i^n,
\end{equation}
where the $\alpha_i$ are the roots in question, and the $p_i$ are
polynomials of degree strictly less than the multiplicity of the
corresponding root. We therefore see that the characteristic roots of~A are $1$ and $2$, whereas those of~B are $2$ and $3$ (the latter two being repeated, and the former two being simple).

We define an equivalence relation over characteristic roots by placing two roots in the same equivalence class whenever their ratio is a root of unity. For $C$ such an equivalence class, write
\[ z_C(n) = \sum_{\alpha_i \in C}p_i(n)\alpha_i^n. \]
Each of A and B has two singleton equivalence classes.

Let $\boldsymbol{u}$ have $k$ equivalence classes $C_1, \ldots, C_k$. Then $k \le m \le N$, and
the exponential-polynomial representation~\eqref{eq:exp_poly} of
$\boldsymbol{u}$ can be rewritten as
\begin{equation}\label{eq:exp_poly_equiv}
              u_n=\sum_{i=1}^k z_{C_i}(n).
\end{equation}

We call a zero of $\boldsymbol{u}$ \emph{simultaneous} if the contributions
of all classes vanish, and \emph{exceptional} otherwise. The zero in~A is therefore exceptional, and that in~B simultaneous.

Our main number-theoretic result (Thm.~\ref{thm:exceptional}) is that,
\emph{at every fixed order, all exceptional zeros occur among the first
$O(s(\boldsymbol{u}))$ terms of the LRS $\boldsymbol{u}$}.
Incidentally, example~A shows that this bound
is the best possible, even at order~$2$. Simply computing this initial
segment of the LRS will therefore pick up all the exceptional zeros
(and quite possibly some simultaneous zeros as well). This takes
polynomial time, since each application of the recurrence increases
the maximum bitsize of the terms computed thus far by at most $O(s)$.

\paragraph*{Bounding the exceptional zeros.}
To get some idea of what is involved in establishing this result, consider
an LRS of order~$2$ given by
\[
                 u_n=a2^n+b3^n,
\]
where $a$ and $b$ are nonzero integers. Any zero of $\boldsymbol{u}$ is
necessarily exceptional. Now if $u_n=0$, then $3^n$ divides $a$, and thus
the bitsize of $a$ is at least~$n$. But $a=3u_0-u_1$, so that
$n=O(s(\boldsymbol{u}))$, as required.

What if we were to add a third summand, say
\[
                 u_n=a2^n+b3^n+c5^n,
\]
with $a$, $b$, and $c$ nonzero integers? Once again, the bitsizes of
$a$, $b$, and $c$ are all $O(s(\boldsymbol{u}))$, since we can recover
these three quantities from $u_0$, $u_1$, and $u_2$ by solving a fixed
system of linear equations. If $u_n=0$, can we still conclude that
\emph{at least one} of $a$, $b$, and $c$ requires $\Omega(n)$ bits?

It is here that another of the December 2026 breakthroughs of Alp\"oge,
Anonymous, and Claude comes into play, namely their resolution of the
weak many-term $abc$ conjecture~\cite{AACabc}. Applied to the equation
$a2^n+b3^n+c5^n=0$, their result tells us that the numerator and
denominator of $b3^n/(a2^n)$, in lowest terms, are bounded by a fixed
power of the product of the distinct primes dividing at least one of the three summands. The point,
of course, is that this product is at most $30|abc|$, however large
$n$ may be. Multiplying the above fraction by $a/b$ we recover
$(3/2)^n$, hence $3^n$ itself is bounded by a fixed power of
$30|abc|$. Taking logarithms now gives us the desired conclusion.

There is a little more to be said in the presence of repeated roots.
Suppose, for instance, that $a$, $b$, and $c$ are themselves the nonzero
values at~$n$ of polynomials of fixed degree with integer coefficients
of bitsize $O(s)$. Their respective bitsizes are now $O(s+\log(n+1))$,
from which we conclude that $n=O(s+\log(n+1))$. Since $\log(n+1)$ grows 
sublinearly in~$n$, we again have $n=O(s)$.

We generalise this argument as follows. Given an exceptional
zero $n$, pick a smallest nonempty collection of \emph{nonzero} summands
in~\eqref{eq:exp_poly_equiv} adding up to zero. There must be at least
two such summands, say $z_C(n)$ and $z_{C'}(n)$. This time, in place
of $3/2$, we have the ratio of a root in $C$ to a root in $C'$. The
crucial observation is that, by construction, this ratio cannot be a
root of unity. As we explain in Sec.~\ref{sec:height}, the \emph{height} of
its $n$th power (the appropriate generalisation of bitsize to algebraic
numbers) therefore grows linearly with~$n$.

For our fixed-order result the weak many-term $abc$ inequality
of~\cite{AACabc} suffices. To obtain the finer dependence on~$k$ reported
below, we extract a more precise estimate from an intermediate step in
the proof of the effective Subspace Theorem, also due to Alp\"oge,
Anonymous, and Claude~\cite{AAC11}.

\paragraph*{Finding the simultaneous zeros.}
Let us return to example~B\@. In order to find the simultaneous zeros of
$\boldsymbol{b}$, we need merely solve the pair of equations
\[
             (n-J)2^n=0 \qquad\text{and}\qquad (n-J)3^n=0.
\]
Dividing through by $2^n$ and $3^n$, respectively, we are left in both
instances with the single linear equation $n-J=0$. Much the same
procedure works whenever all the equivalence classes are singletons.

Suppose now that some class $C$ comprises several roots. Picking any
$\alpha_i\in C$ and dividing $z_C(n)$ by $\alpha_i^n$, we obtain
\[
           \frac{z_C(n)}{\alpha_i^n}
             =\sum_{\alpha_j\in C}p_j(n)
                    \left(\frac{\alpha_j}{\alpha_i}\right)^n .
\]
By the very definition of our equivalence relation, each of the
exponentials on the right-hand side is periodic. 
Fixing the
residue of $n$ modulo a common period $P$ of all these exponentials
(over all equivalence classes) now leaves us with a system of polynomial
equations in a single unknown.

One might reasonably ask how much it costs to compute the characteristic
roots of the LRS and to carry out the various operations on algebraic
numbers implicit in the above account. Somewhat surprisingly, we never
actually compute any of the characteristic roots! Instead, we show how
to construct, in polynomial time and using only rational arithmetic,
an integer LRS $\boldsymbol{w}$ of order at most $N^4$, all of whose
characteristic roots are roots of unity, and such that, for every
$n\in\N$,
\[
      w_n=0 \quad\Longleftrightarrow\quad
      z_{C_1}(n)=\cdots=z_{C_k}(n)=0 .
\]
The construction hinges on the observation that, if $A$ is the companion
matrix of~\eqref{eq:lrs}, the eigenvalues of the linear map
$X\mapsto AXA^{-1}$ are precisely the ratios $\alpha_i/\alpha_j$ that
determine our equivalence classes (see Sec.~\ref{sec:detector}).

For a suitable choice of $P$, each of the $P$ subsequences
$\langle w_{Pt+a}\rangle_{t=0}^{\infty}$, where $0\le a<P$, is now
simply a polynomial in $t$ with \emph{rational} coefficients, which
we can recover by interpolation. If this polynomial vanishes identically
we obtain an entire arithmetic progression of zeros. Otherwise we find
its nonnegative integer roots. At every fixed order $P$ is bounded by
a constant, and the whole procedure takes polynomial time.

\subsection{The dependence on the order}

How essential is it in the above discussion that the order of the LRS
be fixed? In fact, the common period $P$ can be chosen to depend solely
on the number $m$ of \emph{distinct} characteristic roots. Provided $m$
remains bounded, we can allow the multiplicities of the roots to be
arbitrarily large. More precisely, we show that
computing the entire zero set of an LRS is \emph{fixed-parameter
tractable} in~$m$ (Thm.~\ref{thm:full}). The running time of our
algorithm is
\[
                 \exp_2(O(m\log(m+1)))\,s^{O(1)},
\]
where the exponent of $s$ is independent of~$m$. Here and in the sequel
we write $\exp_1(x)=2^x$ and $\exp_{j+1}(x)=2^{\exp_j(x)}$. Logarithms
without a subscript are natural.

Interestingly, if we are merely asked to ascertain whether $u_n=0$
for a \emph{given} index $n$ (written in binary), the problem is
fixed-parameter tractable in the number $k$ of equivalence classes
(Thm.~\ref{thm:point}). To appreciate the distinction, consider the
characteristic polynomial $(X^a-1)^b$, for arbitrary positive integers
$a$ and $b$. We have $N=ab$ and $m=a$, but $k=1$.

Why does it suffice to bound $k$ when testing a single index?
Recall that we compute an initial segment of the LRS in order to pick
up all its exceptional zeros. For $k=1$ there are none, and for $k\ge2$
our bound on their indices is $O(F(k)N^4s)$, where
$F(k)=\exp_2(O(k\log(k+1)))$. Thus, for fixed $k$, we need only
compute polynomially many initial terms of $\boldsymbol{u}$, even at
unrestricted order. Beyond this bound, $u_n=0$ if and only if $w_n=0$.
Now $u_n$ itself may be prohibitively large (even $2^n$ requires
$n+1$ bits to write down), whereas we can compute $w_n$ in time
polynomial in $s+\log(n+2)$, without having to examine all $P$ residue
classes. As we show in Sec.~\ref{sec:algorithms}, even for
$k=1$ the mere act of writing down the zero set as a finite union of
points and infinite arithmetic progressions may require superpolynomial
time.

What about determining whether $\boldsymbol{u}$ has a zero \emph{at all}?
The Skolem Problem was shown to be $\classNP$-hard by Blondel and
Portier~\cite{BP02}. In fact, Akshay, Balaji, and Vyas~\cite{ABV17}
subsequently established $\classNP$-completeness in the special case in
which all the characteristic roots are roots of unity (and hence $k=1$).
For the more general case in which some positive power of each
characteristic root is real, Akshay et al.~\cite{ABMVV20} obtained an
$\classNP^{\mathsf{RP}}$ upper bound.

\subsection{The Skolem Problem at unrestricted order}

Let us return briefly to the upper bound $B$ of Alp\"oge, Anonymous, and
Claude on the index of the first zero of an LRS\@. We give it here for
comparison purposes only, since, as noted earlier, none of our algorithms makes use of it.
Write $M=\max(\{2\}\cup\{|c_i|,|u_i|:0\le i<N\})$. Collecting powers
of $M+1$ in the expression given in~\cite{AAC03}, we obtain
\begin{equation}\label{eq:earlier}
 \begin{aligned}
 Z(\boldsymbol{u})\ne\varnothing&\ \Longrightarrow\ \min Z(\boldsymbol{u})\le B(N,M),\\
 B(N,M)&=A_N(M+1)^{Q_N+N^2}+B_N(M+1)+D_N,\\
 Q_N&=\big((2\cdot N!)^{N!+1}\big)! .
 \end{aligned}
\end{equation}
Here $A_N$, $B_N$, and $D_N$ are positive integers depending only on~$N$.
At every fixed order, $B(N,M)$ is thus a polynomial in~$M$ (albeit of
degree $64!+4$ already at order~$2$). We can therefore compute $B(N,M)$
in polynomial time and write it down using $O_N(s)$ bits, where the
subscript indicates that the implied constant depends on~$N$. Taking
$T=B(N,M)+1$ in the Bounded Skolem Problem and invoking the result 
of~\cite[Thm.~3.1]{BOW26} yields the $\coRP$
upper bound mentioned at the beginning of this introduction.

At unrestricted order, curiously enough, it is the coefficients of the
polynomial that contribute most to the size of the bound. These involve
a factor $\exp_6(2N+N!+440)$, which entails, bearing in mind that $N!\le N^N$
and $N<s$, that $B(N,M)\le\exp_7(O(s\log(s+2)))$ (see
App.~\ref{app:earlier}). Computing successive terms of the LRS up to
this bound yields a $7$-EXPTIME algorithm. By carrying out the
computation modulo suitably chosen integers, one can readily save an
exponential in space.

On the other hand, since $m\le N<s$, our algorithm for computing the
entire zero set runs in doubly exponential time. For the decision
problem we can again save an exponential in space. We summarise these
upper bounds in the table below.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Skolem decision & From \eqref{eq:earlier} & This paper\\
\midrule
Fixed order & $\coRP$ & $\classP$\\
Arbitrary order, deterministic time & $7$-EXPTIME & $2$-EXPTIME\\
Arbitrary order, deterministic space & $6$-EXPSPACE & EXPSPACE\\
\bottomrule
\end{tabular}
\end{center}

To save an exponential in \emph{time} as well, we
revisit the randomised algorithm of~\cite{BOW26}.
How, one might ask, can an algorithm for \emph{Bounded} Skolem
possibly find \emph{all} the zeros of an LRS, of which there may
well be infinitely many? As it happens, for a suitable $q$, each
subsequence $\langle u_{qt+a}\rangle_{t=0}^{\infty}$, $0\le a<q$,
either vanishes identically or has at most $N-1$ zeros. In the former
case we simply record the whole progression. As for the latter,
we show in Sec.~\ref{sec:late} that, if $n$ is a zero
beyond a certain doubly exponential bound, then so are $n+P,n+2P,\ldots$.
But then $n,n+qP,n+2qP,\ldots$ would all be zeros in the very same
subsequence, yielding a contradiction. Since the
\emph{bitsize} of this bound is only singly exponential in~$s$,
keeping careful track of the dependence on the order in~\cite{BOW26}
yields a randomised algorithm running in time $2^{O(s\log(s+2))}$
(see App.~\ref{app:listing}).

We conclude in Sec.~\ref{sec:lean} with an account of our Lean
formalisation. For an independent verification of the December 2026 proofs
we refer the reader to Sutherland~\cite{Sutherland,Sutherland11}.
The computability of the entire zero set, established by Alp\"oge,
Anonymous, and Claude~\cite{AAC03}, has also been formalised in Lean
by Baccetti~\cite{Baccetti} (without however providing any complexity bounds).

\section{Two ways a zero can arise}\label{sec:two}

\subsection{What a repeated root contributes}

Write $S$ for the forward shift, so $(S\boldsymbol{u})_n=u_{n+1}$.
Equation~\eqref{eq:lrs} says that $f(S)\boldsymbol{u}=0$.
Since $f(0)=-c_0\ne0$, all the characteristic roots are nonzero.

Let $\alpha$ run through the $m$ distinct roots of $f$ and let
$j_\alpha$ be its multiplicity. For a simple root the sequence
$\alpha^n$ is a solution by substitution. For a repeated root it
helps to apply one factor of the recurrence to a polynomial times a power.
At index $n$ we obtain
\[
  (S-\alpha)\big(p(n)\alpha^n\big)
       =\alpha^{n+1}\big(p(n+1)-p(n)\big).
\]
Each difference lowers the degree until the polynomial vanishes.
For example, $(S-2)$ sends $(n-J)2^n$ to $2^{n+1}$ and a second
application kills it. This explains the two double roots of
$(X-2)^2(X-3)^2$ in~B\@. It follows that every sequence of the
form~\eqref{eq:exp_poly} solves the recurrence. Indexing the summands
by their characteristic roots, we write this as
\begin{equation}\label{eq:solution}
       u_n=\sum_{\alpha}p_\alpha(n)\alpha^n,\qquad
                   \deg p_\alpha<j_\alpha .
\end{equation}
We allow the zero polynomial throughout. The coefficients lie in the
splitting field of $f$, the smallest field containing $\Q$ and all
its roots.

To see that every solution has a unique such expression, consider the
$j_\alpha$ sequences $n^j\alpha^n$ for $0\le j<j_\alpha$. They are
independent since a nonzero polynomial cannot vanish at all natural
numbers. On their span $S-\beta$ is invertible for $\beta\ne\alpha$.
In the indicated basis it is triangular with diagonal $\alpha-\beta$.
Thus in a putative dependence we can kill every other group by applying
$\prod_{\beta\ne\alpha}(S-\beta)^{j_\beta}$ and still detect any
nonzero part at $\alpha$. This proves independence of all $N$ sequences.
The initial $N$ values are free, so the solution space has dimension
$N$. This proves~\eqref{eq:solution} even for a nonminimal input rule.

\subsection{Which cancellations can repeat?}

The powers $2^n$ and $(-2)^n$ cancel at every odd index. Their quotient
repeats. More generally, use the equivalence relation
\[
 \alpha\sim\beta\quad\Longleftrightarrow\quad
     (\alpha/\beta)^t=1\ \text{for some }t\ge1,\qquad
 z_C(n)=\sum_{\alpha\in C}p_\alpha(n)\alpha^n
\]
for each equivalence class $C$. All distinct roots participate in this
partition, including those with $p_\alpha=0$. A zero of $\boldsymbol{u}$ is
\emph{simultaneous} if every $z_C(n)$ is zero. It is \emph{exceptional}
if at least one $z_C(n)$ is nonzero. In the latter case at least two
nonzero class contributions must cancel. In A the classes $\{1\},\{2\}$
give an exceptional zero at $J$. In B the classes $\{2\},\{3\}$
give a simultaneous zero at exactly the same index.

For example, consider $u_n=(n-20)(1+(-1)^n)(2^n-16)$. The classes
are $\{2,-2\}$ and $\{1,-1\}$. Both contributions vanish at every
odd index and at 20. At the remaining even indices we need $2^n=16$.
Thus the only exceptional zero is 4 and the full answer is
$(1+2\N)\cup\{4,20\}$.

For $t\in\N$ put $\nu(t)=\lceil\log_2(t+1)\rceil$. With $M$ as in
the introduction, set $L=N+2+\nu(M)$. Thus $L=O(s)$.

For $k\ge2$ we use the following constants, with $D=k!$.
\begin{equation}\label{eq:constants}
 C_k=2^{(32(k+1))^{3k+70}(D+1)^7\nu(D+1)^7},
 \qquad F(k)=80(C_k D k)^2 .
\end{equation}
Only the dependence on $k$ will matter for the running time.

\begin{theorem}[Exceptional indices]\label{thm:exceptional}
If $n$ is an exceptional zero of $\boldsymbol{u}$, then $k\ge2$ and
\[
       n\le F(k)N^4 L,\qquad
       F(k)\le G(k):=\exp_2(513\,k\nu(k)).
\]
\end{theorem}

Set $H=F(k)N^4L$ when $k\ge2$, and $H=0$ when $k=1$.
We inspect the $H+1$ terms $u_0,\ldots,u_H$. At fixed order this
amounts to $O_N(s)$ terms. The number of bits in each is
$O((H+1)s)$, since each step multiplies the maximum magnitude in the
current window by at most $1+NM$. The same bound covers intermediate
partial sums. Thus the scan takes polynomial time at fixed order.
The linear estimate concerns the \emph{number of terms}. Example A
shows that even at order two an exceptional index can grow linearly in $s$.

\subsection{How to find a zero beyond the scan}

Choose one representative $\alpha_C$ from each class and a common
multiple $P$ of the orders of the ratios $\alpha/\alpha_C$.
At $n=Pt+a$, $0\le a<P$, the condition $z_C(n)=0$ becomes
\[
       \sum_{\alpha\in C}p_\alpha(Pt+a)(\alpha/\alpha_C)^a=0
\]
after division by $\alpha_C^n$. This is a polynomial equation in $t$.
If all the polynomials vanish identically, take the entire progression.
Otherwise take their common nonnegative integer roots. This finds
every simultaneous zero, including any within the scan. In B both
equations just say $n-J=0$.

Two points remain to turn this observation into an efficient procedure.
We need the bound on cancellation in Thm.~\ref{thm:exceptional}.
We also need to work with the polynomials without computing a splitting
field. We address these questions in turn.

\section{Why cancellation between classes stops}\label{sec:height}

Suppose that $A_n2^n+B_n3^n=0$, with $A_n,B_n$ nonzero integers.
Then $-A_n/B_n=(3/2)^n$. The right-hand side is already in lowest
terms, so $|A_n|\ge3^n$. If $A_n$ is a polynomial in $n$ of fixed
degree with coefficients of $O(s)$ bits, its value has
$O(s+\log(n+1))$ bits. Hence $n\le c(s+\log(n+1))$ for some constant
$c$. Once $n$ is large enough, $c\log(n+1)\le n/2$, giving $n\le2cs$.

With three or more summands we can no longer read off a ratio of powers
from the equation. Also, the characteristic roots may be algebraic
numbers. Our substitute for the reduced fraction is an estimate on
ratios of terms in a \emph{minimal} vanishing sum. We first explain
the two measures of size that occur in the estimate.

\subsection{Heights and prime factors}

For a rational number $a/b$ in lowest terms, its logarithmic height is
$h(a/b)=\log\max(|a|,|b|)$. For example, $h((3/2)^n)=n\log3$.
The radical of a nonzero integer is the product of its distinct prime
divisors. Both $6$ and $2^{100}3^5$ have radical $6$. Thus a large
power can have large height and very small radical.

Here are the precise conventions over a number field $K$.
Its degree $\delta$ is its dimension as a vector space over $\Q$.
The $\delta$ embeddings into $\C$ give the possible ways of replacing
its elements by conjugates while preserving sums and products.
Its algebraic integers form a ring $\OO_K$. Prime ideals
play the role of primes, and the exponent $\ord_{\mathfrak p}(x)$ of
a nonzero prime ideal $\mathfrak p$ in the principal fractional ideal
$(x)$ can be negative for a denominator. The norm
$\mathrm N\mathfrak p$ is the size of $\OO_K/\mathfrak p$. For
$x\in K^\times$ and a tuple $y$ of nonzero elements put
\[
\begin{aligned}
 \delta h(x)&=\sum_{\sigma:K\hookrightarrow\C}
      \log\max(1,|\sigma x|)+
      \sum_{\mathfrak p}\max(0,-\ord_{\mathfrak p}(x))\log\mathrm N\mathfrak p,\\
 \delta\rho(y)&=\sum_{\mathfrak p\,:\,
     \text{the }\ord_{\mathfrak p}(y_i)\text{ are not all equal}}
                    \log\mathrm N\mathfrak p .
\end{aligned}
\]
Set $h(0)=0$. Both conjugate embeddings are counted. The first
formula specialises to the rational height above. It gives
$h(x^n)=nh(x)$ and $h(xy)\le h(x)+h(y)$. The product formula
(App.~\ref{app:abc}) gives $h(1/x)=h(x)$ for $x\ne0$.
The second formula counts a prime ideal once if its exponent
varies among the entries. Scaling every entry by the same nonzero
factor shifts all exponents equally and leaves $\rho$ unchanged.

The field itself has an arithmetic cost. Its discriminant $\disc K$
is the square of the determinant obtained by applying the $\delta$
embeddings to an integral basis of $\OO_K$. We must control this
integer even when the degree is bounded.

\begin{auxlemma}[Weak many-term $abc$]\label{lem:abc}
Let $k\ge2$, $D=k!$ and $[K:\Q]=\delta\le D$. Suppose
$2\le l\le k$ and $y_1,\ldots,y_l\in K^\times$ sum to zero, with
no nonempty proper subsum zero. Then for all $i,j$,
\begin{equation}\label{eq:abc}
 (2D\,64^D)h(y_i/y_j)
 \le C_k\bigl(1+\log|\disc K|+\delta\rho(y)\bigr).
\end{equation}
\end{auxlemma}

\paragraph*{How the lemma bounds an exponent.}
Suppose $a2^n+b3^n+c5^n=0$ for nonzero integers $a,b,c$.
Write $y_1,y_2,y_3$ for the three terms. No two can sum to zero,
since that would leave the third equal to zero. Apply the lemma with
$K=\Q$ and $k=3$. Every prime counted by $\rho(y)$ divides $30abc$.
Hence $\rho(y)\le\log(30|abc|)$ however large $n$ is. Since
$\disc\Q=1$, the lemma gives $h(y_2/y_1)=O(1+\log|abc|)$.
We recover the familiar fraction by writing
$(3/2)^n=(y_2/y_1)(a/b)$. Thus
\[
       n\log 3\le h(y_2/y_1)+h(a/b)=O(1+\log|abc|).
\]
If $a,b,c$ are values at $n$ of fixed-degree polynomials with integer
coefficients of $O(s)$ bits, we again get $n=O(s+\log(n+1))$.

Why insist on a minimal sum? In $(2^n,-2^n,3^n,-3^n)$ the radical
stays bounded while $h(3^n/2^n)$ grows with $n$. The two pairs
cancel independently. We may compare terms only within one minimal
cancellation.

\paragraph*{Where the lemma comes from.}
For two terms the ratio is $-1$, of height zero. The difficulty
starts with three terms. The weak many-term $abc$ theorem in the December sources~\cite{AACabc}
is listed among the additional verified results~\cite{Sutherland}.
To obtain exactly~\eqref{eq:abc} with~\eqref{eq:constants} we use the
proof of the effective Subspace Theorem in Project~11~\cite{AAC11}.
At a key step it describes certain subspaces by which determinants
vanish. Retaining this information lets us deduce that if the height is
too large, some nonempty proper subsum must be zero. A relation with
arbitrary small coefficients would give no such contradiction.
Appendix~\ref{app:abc} gives the deduction.

\subsection{A field whose degree depends only on the number of classes}

We want to apply the lemma to the class contributions. The splitting
field of $f$ can have degree as large as $m!$. We show that the
contributions all belong to a field of degree at most $k!$.
For each class put
\[
 s_C=|C|,\qquad b_C=\prod_{\alpha\in C}\alpha,\qquad
 K=\Q(b_C:C\text{ a class}).
\]
Use each distinct root once. For example, take the three roots
$\sqrt2,-\sqrt2,3$. The two classes have products $-2$ and $3$.
Thus $K=\Q$ even though the splitting field contains $\sqrt2$.
The sum $(\sqrt2)^n+(-\sqrt2)^n$ is rational for every $n$,
since exchanging the two roots leaves it unchanged.

Here is why the same reasoning works in general. If $\alpha_C\in C$, then
$b_C/\alpha_C^{s_C}$ is a root of unity. Consequently two classes
of equal size with the same product coincide. Indeed, the quotient
of their representatives raised to their common size is a root of
unity, and so is the quotient itself.

Every automorphism of the splitting field fixing $\Q$ preserves the
relation $\sim$, so it permutes the classes. A class and its image
have the same size. If the automorphism fixes all the products, the
preceding observation shows that it sends every class to itself.
Conversely, preserving each class fixes its product. Thus the group fixing $K$ is the kernel of the
permutation action on the $k$ classes. Galois correspondence gives
$[K:\Q]\le k!$. Applying an automorphism to~\eqref{eq:solution}
leaves the rational sequence unchanged. Uniqueness shows that it sends
$p_\alpha$ to the coefficient polynomial at the image of $\alpha$.
In particular, every automorphism fixing $K$ fixes $z_C(n)$, giving
$z_C(n)\in K$ for every $C,n$. This argument allows arbitrary
multiplicities.

\subsection{Separating the large power from its coefficient}

Fix an exceptional index $n$. Delete all zero contributions and choose
a smallest nonempty set $I$ of the remaining classes whose contributions
sum to zero. This choice is possible since the whole sum is zero.
It gives $2\le|I|\le k$ and exactly the minimality required in
Lem.~\ref{lem:abc}. We make this choice only in the proof.

Let $\Delta$ be the determinant of the system that determines the
coefficients of~\eqref{eq:solution} from the first $N$ values. By Cramer's
rule $\Delta$ clears the denominators. We use $\Delta^2$ because
it is a nonzero integer. Multiplying all contributions by it keeps
them in $K$ and preserves their ratios. For each class divide
$n=s_C q_C+r_C$ with $0\le r_C<s_C$ and write
\[
    y_C=\Delta^2 z_C(n)=a_C(n)x_C,\qquad x_C=b_C^{q_C}.
\]
Why divide by the class size? For each $\alpha\in C$ we have
$\alpha^n/x_C=\alpha^{r_C}(\alpha^{s_C}/b_C)^{q_C}$. The last factor
is a root of unity. For instance, dividing $(\sqrt2)^n+(-\sqrt2)^n$
by $(-2)^{\lfloor n/2\rfloor}$ leaves $2(-1)^{n/2}$ at even $n$
and zero at odd $n$. In general the only remaining growth in $n$
comes from the polynomials $p_\alpha(n)$.

Appendix~\ref{app:estimates} proves the following bounds, where
$y=(y_C)_{C\in I}$ and $X_n=8N^2 L+N\log(n+1)$.
\begin{equation}\label{eq:weight}
 \begin{aligned}
 a_C(n)&\in\OO_K, & h(a_C(n))&\le X_n,& h(b_C)&\le s_C L,\\
 \rho(y)&\le L+kX_n, &
 \log|\disc K|&\le D\bigl(\nu(D)+2k^2 N L\bigr).&&
 \end{aligned}
\end{equation}
The integer $c_0$ plays the role of $30$ in our three-term example.
Up to sign it is the product of all the roots of $f$ counted with
multiplicities. Hence every prime ideal dividing any $x_C$ divides
$c_0$. It suffices to count the primes dividing
$c_0\prod_{C\in I}a_C(n)$.

\subsection{Recovering the index}

\begin{proof}[Proof of Thm.~\ref{thm:exceptional}]
We need a substitute for $3/2$ that lies in $K$. Two classes may
have different sizes, so we compare products over the same number
of factors by repeating each product once for every root of the other
class. Choose distinct $C,C'\in I$ and put
$\beta=b_C^{s_{C'}}/b_{C'}^{s_C}$. Up to a root of unity this is
$(\alpha_C/\alpha_{C'})^{s_Cs_{C'}}$, so it has infinite multiplicative
order. A pigeonhole argument in App.~\ref{app:estimates} gives
$h(\beta)\ge 1/B_*$, where $B_*=2D\,64^D$. We recover nearly the
whole power $\beta^n$ from $x_C/x_{C'}$ by the identity
\[
 \beta^n=(x_C/x_{C'})^{s_Cs_{C'}}
              b_C^{r_Cs_{C'}}/b_{C'}^{r_{C'}s_C}.
\]
By~\eqref{eq:weight} the two remainder factors cost at most
$2N^3 L$ in height. To bound the first factor, write
$x_C/x_{C'}=(y_C/y_{C'})(a_{C'}(n)/a_C(n))$.
The two coefficients cost at most $2X_n$, so
\[
 n\le B_*h(\beta^n)\le B_*N^2
       \bigl(h(y_C/y_{C'})+2X_n+2NL\bigr).
\]
Put $W=1+D\bigl(\nu(D)+2k^2NL+L+kX_n\bigr)$. By
Lem.~\ref{lem:abc} and~\eqref{eq:weight},
$B_*h(y_C/y_{C'})\le C_k W$. Also $2X_n+2NL\le W$ and
$B_*\le C_k$. We have proved
\begin{equation}\label{eq:scalar}
                   n\le 2C_k N^2 W .
\end{equation}
For fixed order this is $O_N(L+\log(n+1))$. We can now absorb the
logarithm as at the start of this section. Appendix~\ref{app:estimates}
gives the calculation yielding $n\le F(k)N^4L$ and $F(k)\le G(k)$.
\end{proof}

\section{A rational test for simultaneous zeros}\label{sec:detector}

Computing the individual $z_C(n)$ would force us to deal with algebraic
numbers. We want only to know whether \emph{all} these numbers vanish.
We will construct a single sequence of ordinary integers that answers
this question.

\begin{theorem}[A recurrence for simultaneous zeros]\label{thm:detector}
Put $P=P_m=\lcm(1,\ldots,2m^4)$.
In deterministic time polynomial in $s$ we can compute $m,k,P$ and
an integer LRS $\boldsymbol{w}$ with order $r$ and characteristic polynomial $f_w$
such that
\begin{gather*}
 1\le r\le N^4,\qquad f_w\mid (X^P-1)^{2N^2}\quad\text{in }\Z[X],\\
 \forall n\in\N,\qquad w_n\ge0,\qquad
 w_n=0\ \Longleftrightarrow\ (\forall C,\ z_C(n)=0).
\end{gather*}
\end{theorem}

We call $\boldsymbol{w}$ the \emph{detector}. Together the first two theorems give
\begin{equation}\label{eq:union}
 Z(\boldsymbol{u})=\{0\le n\le H:u_n=0\}\ \cup\ Z(\boldsymbol{w}).
\end{equation}
The two sets may overlap. The important feature of $\boldsymbol{w}$ is that every
characteristic root has $P$th power one, even though its multiplicity
may be large.

\subsection{Keeping the class contributions apart}

Write $u_n=\ell A^n x$, where $A$ is the companion matrix advancing
the window of $N$ terms, $x=(u_0,\ldots,u_{N-1})^{\mathsf T}$ and
$\ell=(1,0,\ldots,0)$. The coefficient $c_0$ is nonzero, so we can
recover the preceding window and $A$ is invertible.

Why introduce a matrix? In the row $\ell A^n(x\ell)=u_n\ell$,
every entry is a multiple of the same sum $u_n$. By setting selected
entries of the matrix $x\ell$ to zero we can arrange, in a suitable
basis, for different columns to record different class contributions.

To see how, take the example in Sec.~\ref{sec:two} without the
factor $n-20$, so $u_n=(1+(-1)^n)(2^n-16)$. For this calculation
use diagonal coordinates, with
$A=\operatorname{diag}(2,-2,1,-1)$, $x=(1,1,-16,-16)^{\mathsf T}$
and $\ell=(1,1,1,1)$. In $x\ell$ keep an entry only if its row
and column belong to the same class. This gives
\[
  x\ell=
  \begin{pmatrix}
  1&1&1&1\\1&1&1&1\\-16&-16&-16&-16\\-16&-16&-16&-16
  \end{pmatrix}
  \quad\longmapsto\quad
  Y_0=\begin{pmatrix}
  1&1&0&0\\1&1&0&0\\0&0&-16&-16\\0&0&-16&-16
  \end{pmatrix}.
\]
At $n=4$ the two classes contribute $32$ and $-32$. Their sum is
zero, but $\ell A^4Y_0=(32,32,-32,-32)$ records both contributions.
At every odd index the whole row vanishes.

We can also remove the exponential growth. Multiplying the row on
the right by $A^{-n}$ preserves the test for zero. Here we get
\[
       \ell A^nY_0 A^{-n}=(1+(-1)^n)(1,1,-16,-16).
\]
For diagonal $A$ with entries $\alpha_i$, the $(i,j)$ entry of
$A^nY_0 A^{-n}$ is $(\alpha_i/\alpha_j)^n(Y_0)_{ij}$.
We kept only entries for which $\alpha_i\sim\alpha_j$, so each
multiplier is periodic in $n$.

\subsection{Recognising the classes without diagonalising}

How can we find $Y_0$ in the original coordinates? The update
$T(Y)=AYA^{-1}$ is a rational linear operator on $N\times N$ matrices.
In our example, a matrix with a single $1$ in position $(i,j)$
and zeros elsewhere is an eigenvector of $T$ with eigenvalue
$\alpha_i/\alpha_j$. What replaces these eigenvectors when $A$
has no diagonal form?

Over a splitting field,
decompose the state space into the generalised eigenspaces
$V_\alpha=\ker(A-\alpha I)^{j_\alpha}$. This decomposition follows
by applying the polynomial Chinese remainder theorem to the coprime
factors $(X-\alpha)^{j_\alpha}$ of $f$. Write $E_\alpha$ for the projection that keeps the component in
$V_\alpha$ and kills all the others. These projections are polynomials
in $A$. Put $E_C=\sum_{\alpha\in C}E_\alpha$.
Then
\[
             z_C(n)=\ell A^n E_C x .
\]
Indeed the sequence from $E_\alpha x$ is killed by $(S-\alpha)^{j_\alpha}$,
and the sum of these sequences is $\boldsymbol{u}$. Now use uniqueness
in~\eqref{eq:solution}.

Since $\sum_\alpha E_\alpha=I$, every matrix is the sum of its
blocks $E_\alpha Y E_\beta$. Consider a matrix $Y$ supported on
just one block, so $Y=E_\alpha Y E_\beta$. It maps $V_\beta$ into
$V_\alpha$, and $T$ preserves this block since the projections commute
with $A$. With $\lambda=\alpha/\beta$ we have
\[
 (T-\lambda I)Y=(A-\alpha I)YA^{-1}
                  -\lambda Y(A-\beta I)A^{-1}.
\]
The two operators on the right commute. On the block the first has
$j_\alpha$th power zero and the second has $j_\beta$th power zero.
Every term in the binomial expansion of
$(T-\lambda I)^{j_\alpha+j_\beta-1}$ therefore vanishes there.
This proves that $\lambda$ is the only eigenvalue on the block.

\subsection{Selecting the blocks over the rationals}

Every algebraic conjugate of $\alpha/\beta$ is a quotient of two
roots of $f$, so its degree over $\Q$ is at most $m^2$. If the quotient
has finite order $t$, this degree is Euler's totient $\varphi(t)$ by
irreducibility of the cyclotomic polynomial. For each prime power $p^a$,
$\varphi(p^a)^2/p^a=p^{a-2}(p-1)^2\ge1$ except at $p^a=2$, where it
equals $1/2$. Multiplicativity gives $t\le2\varphi(t)^2\le2m^4$.
In particular $t\mid P$.

While $P$ has short binary length, its \emph{value} can be very large.
For example, a ratio $2/3$ would contribute $(2/3)^P$, which
requires $\Theta(P)$ bits. We avoid forming $T^P$. Put $b_0=N^2$ and let $\chi$ be the characteristic
polynomial of $T$. Form
\[
  R(X)=\prod_{j=1}^{2m^4}(X^j-1)^{b_0},\qquad
  h_1=\gcd(\chi,R),\qquad h_0=\chi/h_1 .
\]
The exponent $b_0=\deg\chi$ ensures that $h_1$ contains the full
multiplicity of every root of unity in $\chi$. All other factors go
into $h_0$, which is coprime to $R$. Find a rational polynomial $h$
congruent to $1$ modulo $h_1$ and to $0$ modulo $h_0$. On a block with $\alpha\sim\beta$, $h_1(T)$ vanishes because
$h_1$ contains the characteristic polynomial of the restriction to
that block. Thus $h(T)$ acts as the identity there. On every other
block $h_0(T)$ vanishes, so $h(T)$ acts as zero.
Thus $\Pi=h(T)$ is the rational projection
\begin{equation}\label{eq:projection}
             \Pi(Y)=\sum_C E_CYE_C,\qquad (T^P-I)^{b_0}\Pi=0 .
\end{equation}
The second identity follows since $h_1$ divides $(X^P-1)^{b_0}$.

We can also recover $k$ from $\Pi$. Solve the linear equations
$Z\Pi(Y)=\Pi(Y)Z$ for an unknown $N\times N$ matrix $Z$, taking
each matrix unit for $Y$. Extending the field leaves the nullity
unchanged. Over the splitting field the image consists of all matrices
that are block diagonal for the classes. The unknown $Z$ must commute
with each $E_C$, so it preserves each class space. Within that space it
commutes with every matrix unit, forcing it to be scalar there. Every
choice of one scalar per class works, so the nullity is $k$.

\subsection{From one row to a nonnegative integer sequence}

Apply the projection to the outer product $x\ell$. Put $Y_0=\Pi(x\ell)$
and form the rational row $r_n=\ell T^n(Y_0)$. Multiplying on the right
by $A^n$ cancels the inverse and gives
\begin{equation}\label{eq:row}
     r_n A^n=\ell A^n Y_0
         =\sum_C(\ell A^n E_C x)\ell E_C
         =\sum_C z_C(n)\ell E_C .
\end{equation}
If every contribution vanishes, then $r_n=0$ by invertibility.
Conversely, multiply~\eqref{eq:row} by the column $E_C A^n x$.
The projections onto different classes have product zero and
$E_C^2=E_C$. The right side reduces to $z_C(n)^2$.
A zero row therefore forces each $z_C(n)$ to vanish.

Why take squares only now? The individual $z_C(n)$ can be complex,
so their squares could cancel. The row $r_n$ is rational, so the sum
of the squares of its entries is zero precisely when the row is zero.
Each of the $N$ row entries is linear in the $N^2$ entries of
$T^n(Y_0)$. To update the squares, keep all pairwise products of these
$N^2$ entries. In tensor notation the state starts at
$y=Y_0\otimes Y_0$ and the update is $S_2=T\otimes T$. Thus
$r_nr_n^{\mathsf T}$ is a rational linear function of $S_2^ny$ in
dimension $N^4$. Writing $U=T^P$ gives
\[
 S_2^P-I=(U-I)\otimes U+I\otimes(U-I).
\]
The two summands commute. Since $(U-I)^{b_0}Y_0=0$,
the binomial theorem gives $(S_2^P-I)^{2b_0}y=0$.

For $y\ne0$, find the first linear dependence
$S_2^ry=\sum_{i<r}d_i S_2^iy$. The monic polynomial
$f_w=X^r-\sum_{i<r}d_i X^i$ divides every annihilator of $y$,
since a nonzero remainder would give an earlier dependence. Hence
$r\le N^4$ and $f_w\mid(X^P-1)^{2b_0}$. For $y=0$ take $f_w=X-1$.
By Gauss's lemma the monic divisor and quotient are integral.
The sum-of-squares sequence satisfies this recurrence. Multiply its
first $r$ values by the product of their positive denominators.
The resulting integer recurrence generates the same positive multiple
of the sum of squares at every index, as required.

\subsection{Why the construction has polynomial bit cost}

We give details since an exponential cost here would affect even the
test of a single index. We use rational linear systems of polynomial
dimension with coefficients of polynomial bit length. Clear denominators
by row products. For integer entries bounded by $2^h$ in magnitude,
every $j$-rowed minor has magnitude at most $j!\,2^{jh}$. After
eliminating a nonsingular pivot block, a remaining entry is a bordered
minor divided by the pivot minor, by the block determinant identity.
Thus elimination with pivoting and reduction of fractions has polynomial
bit cost. This covers ranks, determinants and solutions, setting
free variables to zero and using ratios of determinants.

First compute $m=N-\deg\gcd(f,f')$. For two nonzero polynomials a
monic combination of least degree is their monic gcd. Try increasing
degrees by comparing coefficients in a linear system. B\'ezout's
identity allows multipliers of degrees bounded by the larger input
degree, by reducing one modulo the other polynomial divided by the gcd.
Compute $P$ by successive lcms. It has polynomial bit length since
$P\le(2m^4)!$.

Form $A^{-1}$ and $T$ by rational arithmetic and interpolate $\chi$
from determinants at $0,\ldots,b_0$. The polynomial $R$ has degree
$O(N^{10})$ and the sum of absolute coefficients of every partial
product is at most $2^{2b_0m^4}$. It can be formed by dense
multiplication. We can implement the two congruences for $h$ directly
by solving
\[
  1-h=a\chi+tR,\qquad Rh=c\chi,\qquad
  \deg h,\deg t<b_0,\qquad \deg a,\deg c\le\deg R .
\]
Indeed the first identity says $h_1\mid 1-h$ and the second says
$h_0\mid h$. One may reduce $h$ and the B\'ezout multiplier $t$
modulo $\chi$, and the remaining degree bounds follow by comparison.

Finally, if a matrix of dimension $j$ has common denominator $D_0$
and cleared entries of magnitude at most $B_0\ge1$, its $i$th power
has denominator $D_0^i$ and numerators bounded by $(jB_0)^i$ over
that denominator. Take the product of entry denominators for $D_0$.
This bounds the cost of computing $h(T)$, the initial tensor, the first
$N^4+1$ orbit vectors and the first $r$ outputs, since the exponents
used are polynomial in $N$. It also bounds the denominator product for
the outputs. This completes the proof of Thm.~\ref{thm:detector}.

\section{Listing the zeros and testing a given index}\label{sec:algorithms}

Equation~\eqref{eq:union} leaves us with a sequence $\boldsymbol{w}$ all of whose
characteristic roots are roots of unity. Repeated roots mean that $\boldsymbol{w}$
itself need not be periodic. What repeats is the choice of a polynomial
that gives its values. There may be many such polynomials, so we first
show how to compute just one of them.

\subsection{Evaluating the detector at a distant index}

Let $B_w$ be the companion matrix of $\boldsymbol{w}$. Let $C,V\ge1$ bound the
magnitudes of its coefficients and initial terms respectively.

For $T_r(n)=((n+1)(rC+2))^r$ we claim that
\begin{equation}\label{eq:growth}
       \max_{i,j}|(B_w^n)_{ij}|\le T_r(n),\qquad |w_n|\le V T_r(n).
\end{equation}
Use the maximum norm and abbreviate $B_w$ to $B$ in this argument.
If a product of $j$ factors $B-\lambda I$ with $|\lambda|\le1$ kills
a vector $x$, then $\|B^n x\|\le\|x\|((n+1)(rC+2))^j$.
For $j=0$ we have $x=0$. Otherwise put $y=(B-\lambda I)x$ for one
of the factors. The remaining factors kill $y$ and
$\|y\|\le(rC+2)\|x\|$. Iterating
$\|B^{i+1}x\|\le\|B^i x\|+\|B^i y\|$ and applying induction to $y$ gives
\[
  \|B^n x\|\le\|x\|+\sum_{i<n}\|B^i y\|
  \le\|x\|\bigl(1+n(rC+2)((n+1)(rC+2))^{j-1}\bigr).
\]
This proves the claim by Cayley--Hamilton, taking $j=r$ and using
coordinate vectors and the initial window.

Now compute $B_w^n$ by reading the bits of $n$ from left to right,
squaring and multiplying by $B_w$ when the next bit is one. Every
intermediate power has exponent at most $n$. Partial dot products
are bounded by $rT_r(n)^2$ in matrix multiplication and by
$rVT_r(n)$ in the final application to the initial window. Thus
$O(r^3\log(n+2))$ integer operations on numbers of
$O(\log(V+2)+r\log((n+2)(rC+2)))$ bits suffice. This is polynomial
in $s+\log(n+2)$.

\subsection{One polynomial per residue and a short witness}

Put $D_0=B_w^P-I$. By Thm.~\ref{thm:detector}, $D_0$ is nilpotent,
so $D_0^r=0$ in dimension $r$. Let $\ell_w$ read the first entry
of the initial window $x_w$. For $0\le a<P$ the binomial theorem gives
\begin{equation}\label{eq:residue}
  w_{Pt+a}=q_a(t)=
   \sum_{j=0}^{r-1}\binom tj\,\ell_w B_w^a D_0^j x_w
                 \qquad(t\in\N).
\end{equation}
Here $\binom Xj=X(X-1)\cdots(X-j+1)/j!$, with $\binom X0=1$.
Thus $\deg q_a<r$ and $g_a=r!q_a\in\Z[X]$. Interpolate from the
$r$ values at $t=0,\ldots,r-1$. Their indices are below $Pr$,
so~\eqref{eq:growth} bounds the sample lengths by
$O(\log(V+2)+r\log((Pr+2)(rC+2)))$ bits. Interpolation is a rational
linear system with entries $i^j$, $i,j<r$, of polynomial bit length.
The cost per residue, including multiplication by $r!$, is polynomial in $s$.

\begin{auxlemma}[Short witness]\label{lem:short}
Let $b\ge r$ be an integer with $C,V,P\le2^b$. Every residue class
modulo $P$ containing a zero of $\boldsymbol{w}$ contains one below
$2^{5b^2+4b+1}$. In fact, unless the entire class consists of zeros,
\emph{every} zero in it lies below this bound.
\end{auxlemma}
\begin{proof}
If $g_a$ is identically zero, use index $a$. Otherwise some $i<r$
has $g_a(i)\ne0$. At an integer root $t$ we have
$i-t\mid g_a(i)-g_a(t)=g_a(i)$, since $X-Y$ divides $X^j-Y^j$.
Hence $t\le i+|g_a(i)|$. The index is less than
$P(r+1+r! V T_r(P(r+1)))$. Now $r+1\le 2^b$, $r!\le2^{b^2}$
and $T_r(P(r+1))\le2^{(4b+2)b}$. Substitution gives the stated bound.
\end{proof}

\subsection{Listing the zeros}

\begin{theorem}[Full zero set]\label{thm:full}
For every input, a deterministic algorithm returns $Z(\boldsymbol{u})$ as a disjoint
union of points and infinite arithmetic progressions in bit time
\[
  (G(k)+P_m+s)^{O(1)}
       \ \le\ \exp_2(O(m\log(m+1)))\,s^{O(1)} ,
\]
where $G(k)=\exp_2(513k\nu(k))$ for every $k\ge1$.
All polynomial exponents are absolute.
\end{theorem}

\begin{proof}
Construct $\boldsymbol{w}$ and compute $m$, $k$, and $P$ by Thm.~\ref{thm:detector}.
Compute $H$ and inspect $u_0,\ldots,u_H$ as in Sec.~\ref{sec:two}.
This costs time polynomial in $G(k)+s$ by~\eqref{eq:constants} and
the window growth bound. Now process each of the $P$ residues. If $g_a=0$, record the
progression $a+P\N$. For every other $g_a$, record $a+Pt$ for
each nonnegative integer root $t$. This works by~\eqref{eq:union}
and~\eqref{eq:residue}.

Here is an elementary way to find the required roots in polynomial
time. For a nonzero integer polynomial $g$ of degree $j$, the argument
of Lem.~\ref{lem:short} puts them all in $[0,J]$ for
$J=j+\max_{0\le i\le j}|g(i)|$. To avoid scanning this interval, use
forward differences $\nabla g(X)=g(X+1)-g(X)$. Starting with the constant
$\nabla^j g$, recover at each level the maximal intervals of integers
on which the sign is constant, distinguishing zero. If $\nabla h$
has constant sign on $[a,b]$, then $h$ is monotone on
$[a,\min(b+1,J)]$. After negating if necessary, binary search for
its first nonnegative and first positive value on this piece, allowing
either to be absent. Restore the signs, keep shared endpoints once and
merge adjacent intervals of equal sign. At the final level list the
integers of the zero intervals.

At most $2j+1$ sign intervals occur per level, since the real roots and
the open intervals between them give at most that many pieces on the
real line. The root list has at most $j$ entries. For coefficients of
at most $l$ bits, $\log(J+2)=O(l+j\log(j+2))$. Compute
$\nabla^i g(x)=\sum_{t=0}^i(-1)^{i-t}\binom it g(x+t)$ by Horner
evaluation at arguments at most $J+j$. The intermediate numbers use
$O(l+j\log(J+j+2))$ bits since the absolute weights sum to $2^i$.
This proves polynomial bit cost for the $O((j+1)^2\log(J+2))$ sign
evaluations.

Finally sort the points, remove duplicates, and discard any point $n$
for which the entire progression $(n\bmod P)+P\N$ has been recorded.
There are at most $H+1+Pr$ points and $P$ disjoint progressions. The cost
bound follows from $k\le m$ and $P\le(2m^4)!$.
\end{proof}

In particular the entire computation is polynomial-time at every fixed
order. The least zero is the smallest point or progression start, if any.
For $B\in\N$ count the points at most $B$ and add
$1+\lfloor(B-a)/P\rfloor$ for each progression starting at $a\le B$.
This adds only polynomial dependence on the bit length of $B$.

\subsection{Testing a single index without enumerating the residues}

\begin{theorem}[Testing a given index]\label{thm:point}
Given the recurrence and a binary index $n\ge0$, we can decide
whether $u_n=0$ deterministically in time
$\exp_2(O(k\log(k+1)))(s+\log(n+2))^{O(1)}$.
\end{theorem}

\begin{proof}
For $n\le H$, use the initial scan, which costs time polynomial in
$G(k)+s$. For $n>H$, it suffices to test whether $w_n=0$
by~\eqref{eq:union}. We can do this in time
polynomial in $s+\log(n+2)$ by~\eqref{eq:growth}, without enumerating
the $P$ residues.
\end{proof}

It follows that Skolem belongs to $\classNP$ for any fixed upper
bound on $k$. Theorem~\ref{thm:detector} lets us check the bound in
polynomial time. The scan also takes polynomial time. If it finds no
zero, it remains to test whether $\boldsymbol{w}$ has one. By Lem.~\ref{lem:short}
a polynomial number of bits suffices to guess such an index, since
$\boldsymbol{w}$ and $P$ have polynomial bit length. We can then verify the guessed
index in polynomial time by Thm.~\ref{thm:point}.

\paragraph*{How large must a list be?}
For $v\ge1$ let $p_1,\ldots,p_v$ be the first $v$ odd primes. Put
$u_n=\sum_{i=1}^v\mathbf{1}_{p_i\mid n}$, the number of these primes
dividing $n$. The $i$th summand has period $p_i$, so
$\prod_i(X^{p_i}-1)$ is a characteristic polynomial and $k=1$.
Its degree is polynomial in $v$ by App.~\ref{app:primes}, its
coefficients have magnitude at most $2^v$ and each initial term is
at most $v$. Thus the input has polynomial length in $v$.

The zeros are exactly the indices coprime to $Q=\prod_i p_i$.
By the Chinese remainder theorem they occupy $\prod_i(p_i-1)\ge2^v$
residues modulo $Q$. An infinite arithmetic progression of zeros must
have step divisible by every $p_i$, since otherwise it visits every
residue modulo that prime, including zero. Thus each progression covers
only one residue modulo $Q$. Each occupied residue contains infinitely
many zeros, so even allowing finitely many isolated points we need at
least $2^v$ progressions.

\section{Complexity at unrestricted order}\label{sec:unrestricted}

How much can we gain by allowing randomisation? It turns out that the
algorithm sketched in the introduction for deciding Skolem can, at
essentially no extra cost, give us the entire zero set.

\begin{theorem}[Unrestricted order]\label{thm:unrestricted}
Given an integer LRS $\boldsymbol{u}$ of bitsize $s$, we can compute
$Z(\boldsymbol{u})$ in deterministic time $\exp_2(O(s\log(s+2)))$
and decide Skolem in deterministic space $2^{O(s\log(s+2))}$.

In time $2^{O(s\log(s+2))}$ a randomised algorithm returns a finite
disjoint union $Z'$ of points and infinite arithmetic progressions
such that
\[
  Z(\boldsymbol{u})\subseteq Z' \quad\text{always},\qquad
  \Pr\bigl[Z'=Z(\boldsymbol{u})\bigr]\ge 1-e^{-1}.
\]
\end{theorem}

The deterministic time bound follows from Thm.~\ref{thm:full} since $m\le s$.
For the decision problem choose $b$ as in Lem.~\ref{lem:short}, for
instance the maximum of
$\nu(P)$ and the size parameter $L$ applied to the detector.
Equation~\eqref{eq:union} and the lemma give
\begin{equation}\label{eq:horizon}
  Z(\boldsymbol{u})\ne\varnothing\quad\Longleftrightarrow\quad
  Z(\boldsymbol{u})\cap[0,U]\ne\varnothing,\qquad
  U=\max\{H,2^{5b^2+4b+1}\}.
\end{equation}
A zero beyond $H$ gives a detector zero, hence a short witness
which is also a zero of $\boldsymbol{u}$. Since $b$ is polynomial in $s$ and
$k\le s$, we can write $U$ in $2^{O(s\log(s+2))}$ time by~\eqref{eq:constants}.

\subsection{Space for an exhaustive search}

For any binary endpoint $Y$, choose $h=O((Y+1)s)$ such that
every term through $Y$ has magnitude less than $2^h$. For instance,
use the window growth bound $M(1+NM)^{Y+1}$ and replace the factors
by the next larger powers of two. For each index evaluate the
recurrence modulo $1,\ldots,h+1$, one modulus at a time. A term with
all remainders zero is divisible by their lcm, which is at least $2^h$
by App.~\ref{app:primes}. Hence that term is zero. The index,
modulus, step counter and window of remainders use space polynomial in
$s+\log(Y+2)$. With $Y=U$ this gives the space bound in the theorem.

For comparison, take $Y=B(N,M)$ in~\eqref{eq:earlier}. The same
procedure gives $6$-EXPSPACE by App.~\ref{app:earlier}.
Straight evaluation through $Y$ takes time polynomial in $Y+s$
by the same growth estimate, giving $7$-EXPTIME\@.

\subsection{What about zeros beyond the search interval?}\label{sec:late}

Suppose $u_n=0$ for some $n>U$. Since $n>H$, we have $w_n=0$.
By Lem.~\ref{lem:short}, the whole residue class of $n$ modulo $P$
must therefore consist of zeros of $\boldsymbol{w}$, and hence of
$\boldsymbol{u}$. This observation lets us use the algorithm 
of~\cite{BOW26} for Bounded Skolem to recover
even the zeros \emph{outside} the interval we search. We give the
short argument in App.~\ref{app:listing}.

\section{Formalisation and outlook}\label{sec:lean}

A good place to start is the file \leanfile{MainResults.lean}{MainResults.lean},
which brings together the mathematical results underlying
Thms.~\ref{thm:exceptional}--\ref{thm:unrestricted} in the namespace
\lean{Skolem.Paper}. To check the proofs, run \lean{lake build} in the
top-level directory of the repository~\cite{SkolemLean}.

The Lean proofs allow arbitrary multiplicities and identically zero
solutions. The proofs for deterministic listing and for decision also
cover $c_0=0$. Each name in the right-hand column below links to the
corresponding declaration in the namespace \lean{Skolem}.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical result & Lean declaration\\
\midrule
Weak many-term $abc$ (Lem.~\ref{lem:abc}) & \leandecl{WeakManyTermAbc}{47}{weakManyTermAbcSkolem}\\
Exceptional zeros (Thm.~\ref{thm:exceptional}) & \leandecl{LinearExceptional}{22}{exceptional_zero_linear}\\
Scan length at bounded order & \leandecl{LinearZeroSet}{90}{linearScan_le_fixed_order}\\
Detector in Thm.~\ref{thm:detector} & \leandecl{DetectionRecurrence}{12}{exists_detection_recurrence}\\
Class count from the centre & \leandecl{ImageAlgebra}{52}{torsionImage_center_finrank}\\
Complete zero set & \leandecl{LinearZeroSet}{57}{full_zero_set_linear}\\
Point test for the linear cutoff & \leandecl{ModularHorizon}{46}{point_test_by_detector_linear}\\
Bounds in Lem.~\ref{lem:short} & \leandecl{TorsionWitness}{57}{torsion_residue_witness}, \leandecl{ModularLate}{17}{torsion_late_residue}\\
Search interval in~\eqref{eq:horizon} & \leandecl{ModularHorizon}{100}{modular_horizon}\\
Zeros beyond the interval & \leandecl{ModularLate}{49}{modular_late_progression}\\
Candidates on one progression & \leandecl{ModularFiniteBranch}{41}{modular_finite_branch}\\
Error bound for all candidates & \leandecl{ModularBatch}{47}{Circuit.screen_correct}\\
Randomised listing (Thm.~\ref{thm:unrestricted}) & \leandecl{RandomisedZeroSet}{76}{randomised_zero_set}\\
\bottomrule
\end{tabular}
\end{center}

We used Lean 4.34.1 and Mathlib revision \lean{d13f23b7}. For
Project~11 we used the readable edition at revision \lean{91ea0fd9}
and Sutherland's solution export~\cite{Sutherland11}. We replayed
the new declarations of that export in the Lean kernel. The axiom
checks report only propositional extensionality, classical choice,
and quotient soundness.

\paragraph*{An elementary proof of the digit search.}
The proof in~\cite{BOW26} uses $p$-adic analysis. Readers interested
in a proof using only integer polynomials and congruences will find
one in the files \leanfile{Skolem/ModularSeries.lean}{ModularSeries.lean},
\leanfile{Skolem/ModularDigits.lean}{ModularDigits.lean}, and
\leanfile{Skolem/ModularSearch.lean}{ModularSearch.lean} in the
\lean{Skolem} directory. Each possible next digit is a root of a
polynomial modulo $p$. A root of multiplicity $l$ gives rise to at
most $l$ roots at the next stage, counted with multiplicity.
The file \leanfile{Skolem/RandomisedZeroSet.lean}{RandomisedZeroSet.lean} in the same directory proves
the result for the \emph{entire} output, including the error bound.
The bounded search itself uses no December result. To pass to the
full zero set we use Project~11 via Thm.~\ref{thm:exceptional}.

\paragraph*{Scope of the proofs.}
The formal projection tests orders through $2N^4$, selecting exactly
the same blocks as $2m^4$. Lean verifies integer root sets by bounded
search, whereas Sec.~\ref{sec:algorithms} uses differences. The
digit search uses exact polynomials and classical choice for some
witnesses. The circuit proof works with arithmetic expressions.
The efficient implementations, including gate sharing, the time and
space bounds, the comparison with~\eqref{eq:earlier}, the $\classNP$
observation, and the lower bound on list length are proved in English.

\paragraph*{Does unrestricted Skolem belong to $\classNP$?}
A short witness is available for every nonempty detector zero set.
The bound on cancellation between classes is
doubly exponential in general. Can we reduce its dependence on $k$? Even an
improvement giving polynomially many bits for every exceptional index
would leave the problem of verifying a proposed zero at such an index
in polynomial time when the order varies.

\clearpage
\appendix
\section*{Technical appendices}

\section{From the effective Subspace Theorem to a vanishing subsum}\label{app:abc}

We prove Lem.~\ref{lem:abc}. Its key hypothesis is that no proper
nonempty selection of the terms sums to zero. A linear dependence with
small coefficients would be of little use here. We need coefficients
in $\{0,1\}$. We explain which information in the proof of Alp\"oge,
Anonymous, and Claude~\cite{AAC11} makes this possible.

\paragraph*{Heights and absolute values.}
Let $\delta=[K:\Q]$. Use one absolute value $|\cdot|_w$ for each
embedding $K\hookrightarrow\C$, counting conjugate embeddings separately.
For each nonzero prime ideal $\mathfrak p$ of $\OO_K$, take
$|a|_{\mathfrak p}=(\mathrm N\mathfrak p)^{-\ord_{\mathfrak p}(a)}$
for $a\ne0$, and $|0|_{\mathfrak p}=0$. The norm $\mathrm N\mathfrak p$
is the size of the residue field. For $a\in K^\times$ the product
of all these absolute values is one, since the finite factors multiply
to $1/|\mathrm N_{K/\Q}(a)|$. For a nonzero vector $x$ put
\[
  \|x\|_w=\max_j |x_j|_w,\qquad
  h(x)=\frac{1}{\delta}\sum_w\log\|x\|_w.
\]
Only finitely many summands are nonzero. The product formula makes
$h(x)$ unchanged by scaling $x$ by a nonzero scalar. In particular
$h((a,b))=h(a/b)$ for $b\ne0$, since the scalar height is $h((a/b,1))$.

\paragraph*{The arithmetic input.}
On $K^r$, $r\ge2$, take the list $\mathcal L$ consisting of the $r$
coordinate forms and their sum. Let $T$ be a finite set of prime ideals.
At each embedding and each prime in $T$, choose $r$ distinct forms
$\mathcal L_w$ from the list, making the same choice at conjugate
embeddings. Any such $r$ forms are independent, since a missing
coordinate can be recovered by subtraction. Put
\[
  \Lambda(x)=\prod_{w\mid\infty\ \mathrm{or}\ w\in T}
       \prod_{L\in\mathcal L_w}\frac{|L(x)|_w}{\|x\|_w},
 \qquad
  B_{r,\delta}=2^{(32(r+1))^{3r+70}(\delta+1)^7\nu(\delta+1)^7}.
\]
We use the following intermediate conclusion of Project~11, in the
edition verified by Sutherland~\cite{AAC11,Sutherland11}. Suppose
$x\in K^r\setminus\{0\}$ satisfies
\[
 \Lambda(x)\le e^{-\delta(r+1)h(x)},\qquad
 h(x)>B_{r,\delta}\left(1+\log|\disc K|+
                 \sum_{\mathfrak p\in T}\log\mathrm N\mathfrak p\right).
\]
Then some form in $\mathcal L$ vanishes at $x$, or $x$ lies in
a nonzero proper subspace $U$ with the following property.
Write $p=\dim U$. For each choice of $p$ forms in $\mathcal L$,
take the determinant of their values on a basis of $U$. The list
of those determinants that vanish determines $U$ uniquely among
$p$-dimensional subspaces.

Here is the precise link to the imported proof. We stop in
\texttt{ArithmeticRoth.lean} before the extraction of a normal vector,
using the threshold \texttt{singleBound} of \texttt{ExplicitBounds.lean}
with dimension $r$, list length $r+1$, degree $\delta$ and precision
parameter zero. The list height is zero since its coefficients are
zeros and ones. To read the subspace condition, arrange the basis
vectors as columns of a matrix $M$ and collect its maximal minors
in a vector $m$. By the Cauchy--Binet formula each determinant above
is a linear form in $m$. The imported condition says that the
equations coming from the vanishing determinants have common
solution space $K m$. Thus any other basis matrix satisfying those
equations has proportional maximal minors. These determine the column
space, since $z\in U$ precisely when all $(p+1)$-rowed minors of
$[M\ z]$ vanish, and expansion along $z$ uses only the entries of $m$.

\paragraph*{Why the product bound is exact.}
For two terms the ratios are $\pm1$, of height zero. Otherwise
relabel the terms $y_0,\ldots,y_r$ so that the two entries of interest
occur in $x=(y_1,\ldots,y_r)$. Take $T$ to consist of the primes
where the $|y_i|_w$ are not all equal. Thus the sum of log norms
above is $\delta\rho(y)$. At each selected place omit a
\emph{coordinate} whose absolute value is $\|x\|_w$, always keeping
the sum form. Its value is $-y_0$. Consequently
\[
   \prod_{L\in\mathcal L_w}\frac{|L(x)|_w}{\|x\|_w}
   =\frac{\prod_{i=0}^r |y_i|_w}{\|x\|_w^{r+1}}.
\]
The right side equals one at every omitted prime, even if the terms
share a common factor there. Multiplying and applying the product
formula to each $y_i$ gives $\Lambda(x)=e^{-\delta(r+1)h(x)}$.

\paragraph*{Why the exceptional subspace is impossible.}
Every form has nonzero value at $x$. Suppose the strict height
inequality held, giving $U$ as above. We use the special-forms
argument of Project~11~\cite{AAC11}. Take a nonzero row $a$ annihilating
$U$ and choose $c\in K^\times$ avoiding all $-a_j$. The diagonal map
$J=\operatorname{diag}(c+a_j)$ is invertible. For $z\in U$ we have
\[
    (Jz)_j=(c+a_j)z_j,\qquad
    \sum_j(Jz)_j=c\sum_j z_j+a z=c\sum_j z_j .
\]
Thus replacing a basis of $U$ by its image under $J$ just scales
the rows of each determinant. All these scalings are nonzero,
so the same determinants vanish and $JU=U$. Choose a nonzero value $b$ among the $a_j$. Interpolate
a polynomial taking value one at $c+b$ and zero at all other distinct
diagonal entries of $J$. Applied to $J$ it preserves $U$ and simply
keeps the coordinates with $a_j=b$. Applying $a$ to this projection
of $x$ gives $b\sum_{j:a_j=b}y_j=0$. This subsum is nonempty and
omits $y_0$, contradicting minimality.

\paragraph*{The constant.}
Projecting onto two coordinates can only decrease each local maximum.
Hence $h(y_i/y_j)\le h(x)\le B_{r,\delta}(1+\log|\disc K|+\delta\rho(y))$.
To include the separation factor, set $A=32(k+1)$ and
$E=A^{3k+67}(D+1)^7\nu(D+1)^7$. Since $r+1\le k$ and $\delta\le D$,
\[
 \log_2\bigl(2D\,64^D B_{r,\delta}\bigr)
   \le 8D+E\le 9E\le A^3 E=\log_2 C_k .
\]
This proves Lem.~\ref{lem:abc}.

\section{Arithmetic estimates for the exceptional bound}\label{app:estimates}

Throughout this appendix we keep the order $N$ separate from
$L=N+2+\nu(M)$. Replacing $N$ by $L$ too early would obscure the
linear dependence on input length at fixed order.

\subsection{How large can the class products and the discriminant be?}

The characteristic polynomial $f$ is monic over $\Z$, so all its roots are algebraic
integers. All have modulus at most $M+1$. Indeed, if $|x|>M+1$ then
$M\sum_{j<N}|x|^j<|x|^N$, so the leading term dominates. The bound
holds for every conjugate since the coefficients are rational. Each product
$b_C$ is therefore integral and
\[
  h(b_C)\le s_C\log(M+1)\le s_C L .
\]
Here and below an embedding of $K$ into $\C$ can be extended to the
splitting field.

To bound the field discriminant, we need a basis consisting of algebraic
integers whose conjugates are small. Each $b_C$ has at most $k$ conjugates,
since a symmetry permutes the classes. Its minimal polynomial therefore
lets us reduce all its powers to exponents below $k$. The monomials
$\prod_C b_C^{i_C}$ with $0\le i_C<k$ span $K$ over $\Q$. Indeed, their
span is closed under multiplication, and multiplication by a nonzero
element of this finite-dimensional space is injective, hence surjective.
The span thus contains inverses.

Choose a basis among these monomials. Form a square matrix with one row
for each embedding of $K$ and one column for each basis element, recording
its image under the embedding. Each entry has modulus at most
$(M+1)^{km}$, since $\sum_C s_C=m$. The square of the determinant
is the discriminant of this basis. Changing from an integral basis of
$\OO_K$ multiplies the discriminant by the square of a nonzero integer,
so this bounds $|\disc K|$ from above in absolute value. Hadamard's
inequality bounds the modulus of the determinant by the product of the
row lengths. With $\delta=[K:\Q]\le D=k!$, we conclude that
\[
 \log|\disc K|
 \le\delta\bigl(\log\delta+2km\log(M+1)\bigr)
 \le D\bigl(\nu(D)+2k^2 N L\bigr).
\]

\subsection{Clearing denominators and counting primes}

The initial $N$ values determine the coefficients of all $p_\alpha$.
The corresponding matrix $V$ has entries
$i^j\alpha^i$ in row $0\le i<N$ and column $(\alpha,j)$,
$0\le j<j_\alpha$, with $0^0=1$. The solution formula holds for every
choice of initial values in the splitting field, so the columns span the
whole space. Hence $\Delta=\det V\ne0$. Galois automorphisms permute
the columns, even at multiple roots. It follows that $\Delta^2$ is
rational, and thus an integer by integrality of the entries.

Let $\Delta_{\alpha,j}$ be the determinant obtained by replacing column
$(\alpha,j)$ with the initial values. Cramer's rule gives
$[T^j]p_\alpha(T)=\Delta_{\alpha,j}/\Delta$. Using $n=s_C q_C+r_C$ gives
\[
 a_C(n)=\frac{\Delta^2 z_C(n)}{b_C^{q_C}}
 =\sum_{\alpha\in C}\ \sum_{j<j_\alpha}
   \Delta\,\Delta_{\alpha,j}\,n^j\alpha^{r_C}
       \left(\frac{\alpha^{s_C}}{b_C}\right)^{q_C}.
\]
The ratio in parentheses is the product over $\gamma\in C$ of
$\alpha/\gamma$, hence a root of unity. Every summand is an algebraic
integer. The left side lies in $K$, so $a_C(n)\in\OO_K$.

Under every embedding, all entries of the original and replaced matrices
have modulus at most $\exp(2NL)$, since $N,M+1\le\exp(L)$.
Each determinant has modulus at most
$N!\exp(2N^2 L)\le\exp(3N^2 L)$.
The sum has at most $N$ terms, with $n^j\le(n+1)^N$ and
$|\alpha|^{r_C}\le\exp(NL)$. As $a_C(n)$ is integral, only the
embeddings can contribute to its height. We obtain
\[
 h(a_C(n))\le\log N+6N^2 L+NL+N\log(n+1)
 \le X_n=8N^2L+N\log(n+1).
\]

For any nonempty selection $I$ of classes with $y_C\ne0$, put
$y=(y_C)_{C\in I}$ and $G_0=c_0\prod_{C\in I}a_C(n)$.
Up to sign, $c_0$ is the product of all characteristic roots with multiplicities.
Thus $c_0/b_C$ is an algebraic integer in $K$. At any prime ideal
that does not divide $G_0$, every selected $a_C(n)$ and every $b_C$
has valuation zero. All selected $y_C$ therefore have the same valuation
there. Each prime counted by $\rho(y)$ divides $G_0$ at least once.
Taking norms and using the product over embeddings gives
\[
   \delta\rho(y)\le\log|N_{K/\Q}(G_0)|
   \le \delta\left(\log|c_0|+\sum_{C\in I} h(a_C(n))\right)
   \le \delta(L+kX_n).
\]

\subsection{A height gap by the pigeonhole principle}

Let $\beta\in K^\times$ have infinite multiplicative order.
If $h(\beta)<(\log 2)/(D\,64^D)$, then
$\delta h(\beta^j)<\log 2$ for every $0\le j\le64^D$.
Each power is integral, since even a single prime in its denominator
would contribute at least $\log 2$ to this last height before division
by $\delta$. Also, every image of each power has modulus less than two.

Record the real and imaginary parts under all $\delta$ embeddings.
Divide each coordinate interval $[-2,2)$ into eight intervals of
length $1/2$. This gives $8^{2\delta}\le64^D$ boxes for $64^D+1$
distinct powers. Two powers in the same box differ by a nonzero
algebraic integer whose modulus under every embedding is at most
$\sqrt{2}/2$. Its norm would be a nonzero integer of modulus less
than one. This proves $h(\beta)\ge(\log 2)/(D\,64^D)\ge1/(2D\,64^D)$.

\subsection{Removing the logarithm and bounding the multiplier}

Take $k\ge2$ and set $Q=C_kDk$. The inequality $n\le2C_kN^2W$ reads
$n\le A+\gamma\log(n+1)$, where
\[
 \begin{aligned}
 A&=2C_kN^2\bigl(1+D(\nu(D)+2k^2NL+L)+8DkN^2L\bigr),\\
 \gamma&=2QN^3 .
 \end{aligned}
\]
The useful feature is that $\gamma$ is independent of $L$.
For any integer $a\ge1$, the inequality $\log x\le x-1$ applied to
$x=(n+1)/(a+1)$ gives $a\log(n+1)\le a\nu(a)+n$.
Double the bound on $n$ and use $a=2\gamma$ to obtain
\[
                 n\le2A+2\gamma\nu(2\gamma).
\]
Since $\nu(D)\le D$, the five terms in parentheses in $A$ sum to at most
$13D^2k^2N^2L$. Hence $2A\le52Q^2N^4L$.
Using $t<2^t$ for integers $t\ge1$ on $4Q$ and $N$ gives
$\nu(4QN^3)\le4Q+3N\le7QN$. Thus $2\gamma\nu(2\gamma)\le28Q^2N^4$.
Adding yields $n\le80Q^2N^4L=F(k)N^4L$.

Finally let $u_*=k\nu(k)\ge4$. We have
$D\le k^k\le2^{u_*}$, $\nu(D+1)\le D+1\le2^{2u_*}$,
$32(k+1)\le2^{6\nu(k)}$ and $3k+70\le73k$. Substituting in $C_k$ gives
$\log_2 C_k\le2^{(438+28)u_*}\le2^{512u_*}$. Therefore
\[
 \log_2 F(k)\le 7+2\bigl(2^{512u_*}+2u_*\bigr)
 \le 2^{512u_*+4}\le 2^{513u_*}.
\]

\section{Finite estimates for the algorithms}\label{app:finite}

\subsection{How many useful moduli are there?}\label{app:primes}

For $n\ge1$ put $L_n=\lcm(1,\ldots,n)$ and let $\pi(n)$ count the
primes up to $n$. We use
\begin{equation}\label{eq:lcm}
                         2^{n-1}\le L_n\le n^{\pi(n)}.
\end{equation}
For $0\le i<n$ the number $n\binom{n-1}i$ divides $L_n$. Indeed
its valuation at a prime $p$ is the sum, over $p^j\le n$, $j\ge1$, of
\[
  \left\lfloor\frac n{p^j}\right\rfloor-
  \left\lfloor\frac i{p^j}\right\rfloor-
  \left\lfloor\frac{n-1-i}{p^j}\right\rfloor .
\]
Each summand is zero or one since the two remainders plus one sum
to less than $2p^j$. The average of these $n$ divisors is $2^{n-1}$.
For the upper bound each prime contributes a power at most $n$.

Taking $n=(4(t+1))^2$ gives $\pi(n)>t$ for $t\ge1$, since
$\log_2 n\le8(t+1)$ and $n-1>8t(t+1)$.

\subsection{Computing the entire zero set with randomisation}\label{app:listing}

We follow the proof of~\cite[Thm.~3.6]{BOW26}, keeping track of the
dependence on $N$. Choose a prime $p>N+1$ not dividing $c_0$.
Since at most $\nu(M)$ primes divide $c_0$, App.~\ref{app:primes}
with $t=\nu(M)+N+1$ allows us to take $p=O(s^2)$ and find it by
trial division. Let $q$ be the least positive integer
such that $A^q\equiv I\bmod p$. In fact $q\le p^N$. By Cayley--Hamilton
the powers of $A$ modulo $p$ lie in the span of $I,A,\ldots,A^{N-1}$,
and $A$ is invertible modulo $p$. We can simply enumerate these powers
until we reach $I$ again.

For each $0\le a<q$ consider the subsequence $u_{qt+a}$. If its first
$N$ terms vanish, it vanishes identically by Cayley--Hamilton applied
to $A^q$. Record the whole progression $a+q\N$. Otherwise the
subsequence has at most $N-1$ zeros~\cite[Thms.~2.1 and~2.5]{BOW26}.
\emph{All of them occur by index $U$ in the original LRS\@.}
Indeed, a later zero $n$ would give us infinitely many zeros
$n+jPq$ in this very subsequence, by Sec.~\ref{sec:late}.

Take $R$ least positive with $p^R>U$. On each remaining subsequence
the search of~\cite[Sec.~3.2]{BOW26} determines the possible values
of $t$ one base-$p$ digit at a time. At each positive depth at most
$N-1$ residues survive, so we try $O(1+RpN)$ digits per subsequence.
Let $b_a$ be the maximum bitsize of its first $N$ terms. Taking $N-1$
successive differences adds at most $N-1$ bits. By the proof
of~\cite[Lem.~3.3]{BOW26}, $b_a+N+RN$ base-$p$ digits of precision
therefore suffice, and $b_a=O(qN(s+\log(N+1)))$ by Sec.~\ref{sec:two}.
As in the proof of~\cite[Prop.~3.4]{BOW26}, we compute the required
differences by modular matrix powering, with exponents of
$O(\log(qN+1)+R\log p)$ bits. Since $p^R>U$, each surviving residue
determines at most one index $qt+a\le U$. This gives at most $q(N-1)$
candidates, including every zero outside the recorded progressions.

For each candidate $n$, form a division-free arithmetic circuit for
$u_n$ by repeated squaring. Let $L'$ be the total number of gates
plus the total bitsize of the input constants, allowing one extra
gate per candidate and one for the empty product.
Put $z=4(L'+1)$. Choose $2z$ integers
independently and uniformly from $1,\ldots,2^z$. Keep $n$ if $u_n$
vanishes modulo every one of them, using the \emph{same} moduli for
all candidates.

Clearly we never discard a zero. To see how likely we are to retain
even one spurious point, consider the product $Y$ of all the
\emph{nonzero} candidate terms (the empty product is one). We need
never compute $Y$. Starting with a magnitude bound of $2^{L'}$ for
the inputs and squaring it once per gate gives $|Y|\le 2^{L'2^{L'}}$.
Thus at most $L'2^{L'}$ primes divide $Y$. By~\eqref{eq:lcm} at least
$(2^z-1)/z-L'2^{L'}\ge 2^z/(2z)$ primes up to $2^z$ do not divide $Y$.
If any spurious point survives, every sampled modulus divides $Y$.
This has probability at most $(1-1/(2z))^{2z}\le e^{-1}$.

With shared gates each circuit uses $O(N^3\log(U+2))$ operations.
We can reduce modulo the chosen integer at every gate. The total
bit cost is therefore polynomial in $s,p,q,R$, with an absolute
exponent. Since $q\le p^N$ and $R=O(\log(U+2))$, this gives the
claimed time $2^{O(s\log(s+2))}$.

\subsection{How large is the earlier first-zero bound?}\label{app:earlier}

We check \eqref{eq:earlier} against the definition \texttt{skolemExplicit}
in Project~3~\cite{AAC03,Sutherland}. Its window update uses the
coefficients in reverse order, so we supply $c_{N-1},\ldots,c_0$ and
leave the initial window unchanged. To see which quantities depend on
the magnitudes of the input entries, put $x=M+1$, $\eta=N!$ and $Q=Q_N$.
Write
\[
  E=\exp_6(2N+\eta+440),\quad
  U=(N+1)(\eta+1)E,\quad V=2(N+1)(\eta+1)\eta^3,\quad W=(N+1)Q .
\]
The six exponentiations in $E$ come from two powers of~2 applied to a
tower of height four. The intermediate values in the definition are
\[
  R=N^{N^2+2}\eta(2Q)^N x^{Q+N^2},\qquad
  T=U\bigl(1+Qx+NR+V(x+1)\bigr)+R+1 .
\]
Expanding $B(N,M)=W(T+1)+N+Q$ gives
\[
\begin{aligned}
  A_N&=W(NU+1)N^{N^2+2}\eta(2Q)^N,\\
  B_N&=WU(Q+V),&
  D_N&=W\bigl(U(1+V)+2\bigr)+N+Q .
\end{aligned}
\]
Thus at fixed $N$ the binary length of the bound is $O_N(s)$.

For variable $N$, put $a=N\log(N+1)$. The inequality $t!\le t^t$
gives $\eta\le 2^{O(a)}$. Taking a binary logarithm shows that
$(2\eta)^{\eta+1}\le\exp_2(O(a))$, so a second use of the factorial
inequality gives $Q\le\exp_3(O(a))$. The same bound holds for $(2Q)^N$,
since $\log((2Q)^N)=N\log(2Q)$. Each coefficient
is therefore at most $E\exp_3(O(a))$. Now $N\le s$ and $M\le2^s$,
so $x^{Q+N^2}\le\exp_4(O(s\log(s+2)))$. The largest contribution
comes from $E$, whose argument is already singly exponential.
Consequently $B(N,M)\le\exp_7(O(s\log(s+2)))$.
All the intermediate integers fit in $O(\log B(N,M))$ bits.
Successive multiplication for factorials and binary powering therefore
suffice to construct the bound in space polynomial in $s+\log B(N,M)$.

\section*{Use of generative AI}
We used ChatGPT and Codex to explore proof strategies, derive quantitative
bounds and identify related work. Codex helped develop the mathematical
arguments, write and check the Lean proofs, and prepare the
manuscript, including the complexity analyses. Sections~\ref{sec:intro},
\ref{sec:height}, and~\ref{sec:lean} describe our use of the earlier
Lean results of Alp\"oge, Anonymous, and Claude.

\clearpage
\bibliography{skolem-lics27-v3}
\end{document}